\documentclass[10pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hmargin=1.04in,vmargin=0.96in]{geometry}
\usepackage{enumitem,graphicx,caption,fancyhdr,xcolor,placeins}
\definecolor{ink}{HTML}{182E3A}
\definecolor{jade}{HTML}{006B60}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={What fixed-length counts and timed photon histograms identify},pdfauthor={Mark Gladden - Astra 6.2}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\one}{\mathbf 1}\newcommand{\diag}{\operatorname{diag}}\newcommand{\sy}{\operatorname{sym}}
\newcommand{\TV}{d_{\rm TV}}\newcommand{\tr}{\operatorname{tr}}\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\mathrm d}
\newcommand{\titletext}{What fixed-length counts and timed photon histograms identify}
\newcommand{\abstracttext}{We study which features of a finite Markov chain survive three different operations: erasing the order of a block of visits, retaining only an unordered pair of photon labels and a timer bit, and counting locally ordered words of those bits and labels. For a stationary chain on $n$ known states with positive stationary masses and holding probabilities, one population count law at any prescribed length of at least $3(n-1)$ determines all principal minors and count laws at every length. For two specified rapidly mixing chains on a labelled ring, distinguishing their absolute ring affinities requires exponentially many raw visits if only independent count bags are released. With state-resolving Poisson emissions of unknown brightness, two tagged pair histograms at one known timer rate (the first mask fixed, the second chosen from its population table) recover the physical generator up to reversal. With possibly confused colours, the population probabilities of bounded chronological words instead determine the entire stationary photon-epoch law of marks and gap lengths, even at deficient observable rank. We give conditions for recovery of physical parameters, an explicit clock alias, and event-budget comparisons for calibrated experiments. The sample bounds concern the specified measurements and targets, not estimates of arbitrary hidden kinetics or heat dissipation.}
\title{\titletext}\author{Mark Gladden - Astra 6.2\\[-1pt]\small EQP.ai research laboratory}\date{}
\begin{document}
\maketitle
\begin{abstract}\abstracttext\end{abstract}
\tableofcontents
\section{Three ways to forget a path}
Consider a switching emitter that visits sites labelled $i$ and $j$. Storing a bag with two $i$'s and one $j$ loses the distinction between $iij$, $jii$ and $iji$. Yet the last word contains a round trip. If $F_{ij}=\pi_i P_{ij}$ is a stationary flux, $a_i=P_{ii}$, and $s=F_{ij}+F_{ji}$, write $N_v$ for the number of visits to state $v$ in the block. For $i\ne j$ the \emph{sum} of those three ordered-word probabilities is
\[
       \Pr(N_i=2,N_j=1\mid\text{block length }3)=a_i s+\pi_i P_{ij}P_{ji}.
\]
The length-two bag law supplies $s$, the diagonal holding probability $a_i$ and the stationary masses. Subtracting $a_i s$ gives the product of the two directed fluxes after multiplication by $\pi_j$. Thus both fluxes are known as an unordered pair; neither has been called forward. This inference rests on observations of three consecutive visits to resolved states and a Markov model. It is not the relative entropy of a histogram and its reversed histogram: those histograms are identical.

Here we separate three instruments. A passive bag counts all labels on a run of prescribed length and does not keep a prefix. At a positive reversible base, a nonzero divergence-free circulation can preserve the length-two bag law while creating positive stationary path entropy production. A strict pair histogram counts unordered endpoints of successive retained visits or photons, possibly with one comparison bit attached, erasing the order of its records. A local word counter instead sees overlapping endpoint pairs in chronological order before erasing the trace. The last instrument has more information even if its file is smaller. A state-dependent mask is applied before the next retained visit is selected, not afterwards to a completed bag. The sample unit in the first experiment is a raw snapshot, in the latter experiments an accepted interval unless stated otherwise. Population identification means equality of entire laws, not accurate inference from one record.

Our arguments exploit three structures. A single layer of a rational series reconstructs a determinant pair face by face. Selective retention turns a skew current into measurable quadratic forms. Finally, bits attached to successive gaps give a transfer representation from which a continuous family of time transforms can be reconstructed. The counterexamples track exactly which information has or has not been exported.

\section{One layer of a count-generating series}
Let $P$ be a row-stochastic matrix on $V=\{1,\ldots,n\}$. Write $\nu$ for an initial probability row, $X=\diag(x_1,\ldots,x_n)$, $x_A=\prod_{i\in A}x_i$ and $B_k=\nu X(PX)^{k-1}\one$. Its coefficients are unconditional probabilities of labelled multiplicities. With brackets denoting homogeneous parts, the formal series about zero satisfies
\begin{align}
 F=\sum_{k\ge1}B_k=H/D,\quad D&=\det(I-PX),\label{eq:count}\\
 H&=\det[I-(P-\one\nu)X]-D .\notag
\end{align}
This follows by the determinant lemma and a formal geometric series. Frequency-count generating functions for Markov chains go back at least to Good \cite{good}. Both polynomials are multiaffine. No fraction reduction is involved.

\begin{theorem}\label{th:one}
Let $n\ge2$, $P_{ii}>0$ for every $i$, and suppose the initial law is stationary with full support. At any prescribed $N\ge3(n-1)$ the single population law $B_N$ determines the canonical pair $(H,D)$, every principal minor of $P$, and $B_k$ at every $k\ge1$. Foreknown full-support nonstationary preparation also suffices. Irreducibility and positive off-diagonals are not required.
\end{theorem}
\begin{proof}
At stationarity the expected fraction of visits to $i$ is $\nu_i$. In the alternate setting $\nu_i$ is given. A pure-$i$ bag has probability $\nu_i a_i^{N-1}$, which determines $a_i=P_{ii}$. On a coordinate axis $H=\nu_i x_i$ and $D=1-a_i x_i$. Now take a face $A$ of size $m\ge2$, set variables outside $A$ to zero, and suppose two admissible pairs coincide on every smaller face. On $A$ they differ by $D'=D+dZ$, $H'=H+hZ$, $Z=x_A$. For $t=N-m$, division of the equality of layers by $Z$ gives
\[
 \left[\frac{hD-dH}{D(D+dZ)}\right]_t=0 .
\]
On the $i$-axis this gives $h a_i^t=d\nu_i t a_i^{t-1}$. Thus $d=0$ gives $h=0$. Otherwise $\nu_i/a_i=\rho>0$ on $A$ and $h=t\rho d$.

Suppose $N\ge3m$. Let $E=\sum x_i\partial_{x_i}$. On every proper face $Z$ vanishes and $[E(1/D)]_t=[t/D]_t$. Hence $[(H+\rho ED)/D^2]_t=0$ there. The numerator is multiaffine. For a minimal nonzero proper coefficient $c$ on $J\subsetneq A$ and any $i\in J$, examine the monomial $x_J x_i^{t-|J|}$ on that face. Its coefficient is $c(t-|J|+1)a_i^{t-|J|}$, a contradiction. The empty coefficient already vanishes. Consequently $H=-\rho ED+kZ$, and $H'=-\rho ED'+(k+N\rho d)Z$. Set $z=Z/D$. The layer of the difference of the fractions is the degree-$N$ part of
\begin{align*}
 -N\rho\log(1+dz)+(k+N\rho d)\frac{z}{1+dz}-kz
 =\sum_{r\ge2}(-d)^{r-1}\big[k+N\rho d(1-1/r)\big]z^r .
\end{align*}
For $r=2$ then $3$ test $Z^r x_i^{N-rm}$. No higher power contributes since $m\ge2$, and the leading coefficient is $\tbinom{N-rm+r-1}{r-1}a_i^{N-rm}\ne0$. This forces $k=-N\rho d/2=-2N\rho d/3$, impossible. We have proved uniqueness on the face.

Induction through $m=n-1$ suffices. At $x=\one$, $D(\one)=0$ fixes its top coefficient $d_V$. The identity $F(s\one)=s/(1-s)$ gives $[x_V]H=-d_V$. Finally $[x_A]D=(-1)^{|A|}\det P_A$. All coefficients at other lengths follow by expansion of \eqref{eq:count}. The argument can be used as an exact decoder: the axis equation after removing $Z$ fixes the numerator change affinely in the unknown denominator change. Solve the remaining univariate coefficient equations on each face. There is only one common solution. No numerical conditioning, spectral simplicity, fast runtime or coprimality follows.
\end{proof}
Five visits can fail for the pair-face calculation itself. With equal stationary masses, equal hold $a$ and jumps $au,aw$, the normalized pairs $(u+w,uw)=(11/2,4),(17/2,3)$ give the same length-five face coefficients $1,35/2,155/2,155/2,35/2,1$. Positive small $a$ permits filling row and column deficits with two more labels. Other faces need not match. More generally the face lemma cannot replace $3m$ with $3m-1$ for arbitrary multiaffine pairs: choose $H=-\rho ED+kZ$ with $k=-N\rho d/2$. The quadratic coefficient vanishes and the cubic has degree $>N$. With zero holds even the padding on an axis can disappear. If $D=1-pxy$, $H=\nu_i x+\nu_j y+sxy$, odd layers miss $s$, while even layers give only $sp^{N/2-1}$. These are not counterexamples to all possible global decoders.

Pemmasani \cite{pem} classifies the occupation-time law of an irreducible continuous-time chain: at stationarity, reversal of certain blocks leaves the law unchanged. One continuous exposure is not one discrete visit count. The ancillary file \href{https://arxiv.org/src/2611.14587v2/anc/lean/PaperC/MAP.md}{\texttt{lean/PaperC/MAP.md}} in \cite{pem} also explicitly lists a universal count-horizon bound, a generic result and a five-visit corollary under a separate hypothesis. We give the positive-hold reconstruction above as a direct proof, not as a priority claim or a comparison of constants. The corresponding irreducible all-length classifications, where applicable, can be combined with Theorem~\ref{th:one}; the theorem does not identify every oriented $P$. In particular a generic known positive start in the irreducible case has the oriented identification guaranteed by the corresponding all-length classification, with a possible exceptional set of starts depending on the chain.

\subsection{Entropy from a few bags}
Given $B_2$ and $B_3$, put $p=P_{ij}P_{ji}$. The paired fluxes are the two roots of $z^2-sz+\pi_i\pi_jp=0$. Writing $J=\sqrt{s^2-4\pi_i\pi_jp}$, the edge contributes $J\log[(s+J)/(s-J)]$ to stationary path entropy production. Conventions are zero on an absent or balanced edge and infinity for a strictly one-way edge. No positive hold is needed for this argument. $B_2$ alone cannot distinguish a reversible interior flux matrix from its perturbation by a small divergence-free skew circulation when $n\ge3$.

At length three alone, $a_i$ is known from the pure bags. Observations with one exceptional colour give the two linear rows $(a_i,\pi_i),(a_j,\pi_j)$ for $(s,p)$. Generically the rows are independent. On a complete graph a second choice of edge orientations preserving stationarity must flip a subset of edges whose current is by itself divergence-free. On every proper nonempty edge set this is a proper linear condition on the cycle space: take a simple cycle meeting the set and its complement and restrict its circulation. The cycle block of the complete graph is connected. Removing the finite union of these subspaces and zero-edge hyperplanes suffices, and small cycle perturbations are attainable without altering diagonals or masses. This proves generic identification up to simultaneous reversal. At \emph{any} positive-hold chain, length six instead determines the canonical coefficients on each pair face by the preceding proof ($n=2$ is harmless); the pair flux sum and product follow from the reconstructed two- and three-visit face laws.

\section{The first separating length for a labelled ring}
Take an $L=n-2\ge8$ ring, put $b=\lfloor L/2\rfloor$, and add a triangle over each edge $(0,1)$ and $(b,b+1)$, using one new vertex per triangle. Assign symmetric edge weights $c=1/4$, holding fills the row, and add a signed circulation $j=1/12$ on each triangle oriented along its forward ring edge. Let $W_+$ and $W_-$ differ only by reversing the second circulation. Both are doubly stochastic.
\begin{proposition}\label{prop:ring}
For $P_\pm=qW_\pm+(1-q)\one\pi$, $0<q<1$ and $\pi_i=1/n$, the first different count layer is $m=b+2$. At $q=1/2$, testing the known labelled pair for error at most $1/3$ takes $\exp(\Theta(n))$ raw snapshots in independent count bags with adaptively chosen lengths, versus $\Theta(n)$ with ordered records.
\end{proposition}
\begin{proof}
A base path must make at least $b+1$ steps to traverse a biased edge of each triangle. On shorter paths that touch only the flipped triangle, reversal exchanges the two model weights. If only the other triangle is used, weights are unchanged. Uniform starting masses matter here. In the first possible layer, one visit to each of $0,\ldots,b+1$ admits exactly two base paths. Their probability difference is $4j^2c^{b-1}/n$. Conditional on reset positions, independent stationary base blocks add their count vectors. Any reset in this first layer leaves only shorter blocks, so the dense gap is $\Delta=q^{b+1}4j^2c^{b-1}/n$. Crossing a shortest corridor is necessary: its ends each have two choices of biased edge. There are four signed bags for odd $L$ and eight for even $L$ (a second equal-length corridor), of magnitude $\Delta$. Hence the first-layer TV distance is $2\Delta$ or $4\Delta$ respectively.

The full base ring minor difference is $(-1)^{L-1}4j^2 c^{L-2}$: fixed points and disjoint transpositions contribute equally; only the two ring cycles remain. The dense ring minor retains this distinction for at least one reset probability in $\{1/3,1/2\}$, since a rank-one update is affine after removing $q^L$. More precisely, writing $\epsilon=1-q$ in \eqref{eq:count}, rank-one updating gives $D_P(X)=D_W(qX)-(\epsilon/q)H_W(qX)$ and $H_P(X)=H_W(qX)/q$. All smaller base minors agree since a simple cycle beyond a triangle traverses the ring. In degree $m<L$ the first difference of $H_W=D_W F_W$ equals that of $F_W$. Thus the dense principal minor on $\{0,\ldots,b+1\}$ already differs by signed $(-1)^{m-1}\epsilon\Delta$. Every smaller minor agrees. This proves a linear-order worst-case lower length complementing the single-layer upper even for strictly positive quickly mixing chains.

For a bag of length $K$, couple reset flags. Conditional on all base runs having at most $b+1$ states the bags couple exactly, giving $\TV\le K q^{b+1}$. A sharper bound notes that an offending block crosses an unbiased corridor of length $d\ge b-1$ without a reset. Let $0<r<1$ solve $r+r^{-1}=[1-q(1-2c)]/(qc)$. Starting at site one of a corridor, the probability to reach its far end before returning to zero or resetting is $(r^{-1}-r)/(r^{-d}-r^d)\le r^{d-1}$, by the second-order killed-walk recursion with endpoints $0,1$. The last departure from a boundary has unconditional stationary probability $qc/n$ in any one orientation at a given step. Union over four directions and $K$ positions. Across fresh records couple along common histories, giving $\TV\le (4qc/n) M r^{b-2}$ under a pathwise total budget $M$. At $q=1/2$ an equal-prior test requires $M\ge (2n/3)(3+2\sqrt2)^{b-2}$. Conversely estimate the first-layer witness probability to error $<\Delta/2$ using $O(\Delta^{-2})$ repetitions. Multiplication by $m$ retains exponential order. An ordered pair has signed indicator on one changed edge with mean $\pm 2qj/n$ and variance $O(1/n)$; conversely, an ordered path sees a changed row with probability at most $3K/n$. The common-history bound proves the matching ordered lower.
\end{proof}
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/ring.pdf}
\caption{Two circulations, one passive obstruction (Proposition~\ref{prop:ring}). The arrows show only the two added currents of $W_+$; ordinary edges are bidirectional, and holding and uniform reset transitions are omitted. $W_-$ reverses just the lower circulation. For $L=8$, $b=4$, $q=1/2$, the first separating layer has eight signed cells of magnitude $1/737280$, giving total variation $1/184320$. The testing target is the affinity modulus on the known labelled ring, not mean entropy production.}\label{fig:ring}
\end{figure}

Figure~\ref{fig:ring} shows the ten-state case. The target can be the modulus of the affinity around the \emph{labelled} ring. It is zero versus $2\log[(q(c+j)+\epsilon/n)/(q(c-j)+\epsilon/n)]$, with limit $2\log 2$. Reversal of both circulations does not change this target. Each edge's two fluxes are the same \emph{unordered} pair in the two models, so even the mean entropy production is identical. There is no exponential lower bound here for estimating it. Coarse-grained bounds on entropy production \cite{skinner} address a different loss of information, namely missing degrees of freedom. Nor may one take overlapping subwindows out of a record or select its end according to interior states. Hidden cycle signs also enter determinantal point-process sampling bounds \cite{urschel}; those observations are subsets rather than stationary path counts.

\FloatBarrier
\section{Changing the observation before erasing the order}
Retain each raw visit to $i$ with probability $b_i$ independently conditional on the trajectory. Record its label and the next accepted label as an unordered pair. Start at a typical accepted event, not at the first event seen after opening a shutter. First use uniform thinning $d=1/2$ to give the baseline event chain $T=dP[I-(1-d)P]^{-1}$, positive for every irreducible raw chain, even if periodic. Write $G=\diag(\sqrt\pi)T\diag(\sqrt\pi)^{-1}=S+K$, $S$ symmetric and $K$ skew. The baseline unordered table gives $\pi$ and $S$ by splitting each nonloop cell in half before stationary normalization. On this event stream choose additional calibrated retentions $b$ and write $W=\diag(1-b_i)$. A full mask has $b_i>0$ at every site. Split each nonloop cell equally between its two orders. Multiplying entry $(i,j)$ of this symmetric table by $(\pi b)/(b_i b_j\sqrt{\pi_i\pi_j})$, where $\pi b=\sum_i\pi_i b_i$, gives $Y_b$. For $0<W<I$,
\begin{equation}\label{eq:mask}
 Y_b=\sy[(I-GW)^{-1}G],\qquad
 X_b=(W+WY_bW)^{-1}-Z=K Z^{-1} K^\top,
 \quad Z=W^{-1}-S .
\end{equation}
Indeed the ordered pair flux is $\diag(\pi_i b_i)(I-TW)^{-1}T\diag(b)/(\pi b)$. Expand the resolvent and take its symmetric part. Since $G$ is a contraction by conditional Jensen in stationary $L^2$, $Z>0$ for $0<W<I$. The identity $\sy[(Z-K)^{-1}]=(Z+K)^{-1}Z(Z-K)^{-1}$ gives \eqref{eq:mask}. At boundary masks use the forward form $H=(I-WS)^{-1}W$ and the geometric expansion on its support. Always $K\sqrt\pi=0$. Changing every sign in $K$ is exactly time reversal.

\begin{theorem}\label{th:settings}
For each fixed irreducible finite chain, the baseline and two independent continuous full masks on an interior box identify the raw chain up to reversal almost surely. There is no universally successful preselected triple for $n\ge7$. Four deterministic settings suffice for every chain when the last two are designed together after seeing the first two population histograms. Four are necessary for arbitrary deterministic positive-retention adaptive designs at $n\ge8$, or at $n\ge5$ if the second mask strictly thins the first at every site.
\end{theorem}
\begin{proof}
Write $M=Z^{-1}$. The first random mask measures the square $-A^2$ of $A=M^{1/2}KM^{1/2}$. Generically its positive frequencies are distinct except for the required pair in each real rotation plane. To see this for a fixed rank-$2r$ skew $K$, start with a nonsingular two-site principal block and extend by pairs via nonzero off-diagonals of the remaining skew Schur complement. The continuous extension $M=W^{1/2}(I-W^{1/2}SW^{1/2})^{-1}W^{1/2}$ has rank and support restricted to the chosen coordinates on each face. Turn on each new pair weakly; exactly one new arbitrarily small positive frequency appears. Turn on remaining coordinates last. After clearing the denominator, the discriminant of the degree-$r$ polynomial in $z^2$ given by $\det(I-WS+zWK)$ is therefore nonzero. The splitting holds almost surely in any interior box.

Choose quarter-turns $J_j$ in the resulting planes, with frequencies $\sigma_j$. The only alternatives are $A=\sum_j e_j\sigma_j J_j$, $e_j=\pm1$. With $M_2$ from the second random mask and $H=M^{-1/2}M_2M^{-1/2}$, the $(1,j)$ block of $AHA^\top$ determines $e_1e_j$ whenever the block coupling is nonzero. For nonzero fixed $u,v$, $u^\top M_2v$ is not identically zero as a function of the rejection probabilities. Either $u_iv_i\ne0$ for some $i$ and the linear term of $M_2=W+WSW+\cdots$ suffices, or disjoint supports give a nonzero coefficient $u_i S_{ij}v_j$ at degree two. All these finitely many tests succeed almost surely conditional on the first mask. An $s$-point coordinate grid gives failure probability at most $[n(2r-2)+n(r-1)]/s$ for $r\ge2$ by polynomial degrees of the discriminant and coupling numerators. Undo thinning by $P=T[dI+(1-d)T]^{-1}$.

For deterministic design use the baseline and one strictly subordinate mask first. The range $E$ of $K$ is the range of its first quadratic response. In an orthonormal frame $F$ of $E$ write $K=FLF^\top$. Let $D_1=F^\top M_1F$, $R_1=LD_1L^\top$, both positive definite, and $O=R_1^{-1/2}LD_1^{1/2}$. A new mask now supplies $O H O^\top$ for the known input $H=U^\top M U$, $U=FD_1^{-1/2}$. A generic mask gives simple $H$: activate independent rows of $U$ successively with small weights as above, this time adding one rank at each step. In that eigenbasis a further generic mask has nonzero $(1,j)$ entries by the same linear/quadratic argument. The first conjugate determines the output eigenaxes, and the second gives their relative signs. Both masks are designed from $S,F,D_1$; no intermediate acquisition is needed. Zero and two-dimensional current supports need at most the first two acquisitions.

To obstruct a fixed panel of $m\ge2$ positive masks, use the first mask as coordinates, with rank-one symmetric event kernel $vv^\top$ and $v=\sqrt\alpha$, $\alpha$ its event probabilities. Relative to the first mask $b^0$, use the signed $W=I-\diag(b_i/b_i^0)$ and $H=W(I-vv^\top W)^{-1}$. Ratios above one are algebraic, not physical probabilities. Choose a two-plane $U\subset v^\perp$ invariant for the first remaining compressed $H$. Remove $U$ and the images of $U$ under the other $m-2$ compressed forms. If $n\ge2m+1$ there is a second two-plane $V$ in the remainder. For skew rotations $J_U,J_V$ on these planes, $J_U H J_V=0$ at every setting. Expand $(I-(vv^\top+K)W)^{-1}(vv^\top+K)$ about $K=0$; its middle increment is $K(I-HK)^{-1}$ between transposed known factors. On symmetrization odd terms vanish and no mixed-plane word survives. Therefore $t(J_U\pm J_V)$ give identical reports but different reversal orbits. Small $t$ gives positive raw chains by continuity of inverse thinning. Choosing $\alpha_i\propto b_i^0$ centres both raw chains at the uniform iid kernel.

For a three-step adaptive tree the first data fix the second mask. On $v^\perp$ its form has a definite or totally isotropic four-plane for $n\ge8$: if neither inertia exceeds three, combine opposite-sign eigenvectors and use the kernel, yielding isotropic dimension $\dim(v^\perp)-\max(n_+,n_-)\ge4$. Strictly subordinate masks instead give definiteness already at $n\ge5$. Compress to frame $F$ of this plane and let $D$ be the positive signed compression or $I$ in the isotropic case. All $K=tFD^{-1/2}JD^{-1/2}F^\top$ with orthogonal skew $J$ give exactly the same second response. Fix the third mask from that common branch; diagonalize its whitened four-dimensional compression. The two $J$'s equal to a quarter-turn on the first coordinate plane and opposite quarter-turns on the second have the same conjugate of this diagonal matrix. They are not equal up to sign. Compactness allows $t$ small enough before the third choice. This proves the adaptive obstruction. A related two-setting ambiguity fixes one small true rank-four current first, then changes just one measured rotation-plane sign for each realized subordinate mask in a compact interior box. The competing kernel depends on that mask; this does not contradict the three-setting almost-sure result.
\end{proof}

\paragraph{Uniform fixed panels on a positive class.}
Fix $P_{ij}\ge p$, $0<p<1/n$, and use an unthinned baseline so $S_{ij}\ge p$. The previous obstruction gives at least $\lceil n/2\rceil$ positive settings for $n\ge5$. Even without a positive first mask, a virtual uniform baseline and the same dimension argument for $m$ actual forms give at least $\lceil n/2\rceil-1$ nondead settings if hard blackouts are allowed. At most $3n-2$ multilevel settings suffice with a uniform square-root inverse. Use a baseline, $n$ single-site rejections, and $2n-3$ sweeps $W=\delta\diag(1,t,\ldots,t^{n-1})$ at distinct positive $t<1$. To verify the claim, for two normalized nonzero skew matrices $A,B$ consider $AHB^\top+BHA^\top$. The singleton responses can all vanish only if column supports $I,J$ are disjoint: $xy^\top+yx^\top=0$ implies one factor vanishes. Row supports are then disjoint too. For $D(t)=\diag(t^i)_{i=0}^{n-1}$, the sweep's second-order block is $A D(t)S D(t) B^\top$. Its least power of $t$ has unique pair $\min I,\min J$ and nonzero coefficient. After division by $t$ the polynomial has degree at most $2n-4$. On the compact disjoint-support class the maximum of its norms at the chosen nodes thus has a positive minimum. Since $H=W+WSW+O(\delta^3/(1-\delta))$, one common small $\delta>0$ works. Compactness again bounds the maximum mixed response away from zero for all normalized $A,B$. Set $A=K-L$, $B=K+L$ and use homogeneity. Changes of $S$, and of the computed forms, are Lipschitz in the measured baseline on this compact class, giving
\[
 \|K-L\|_F\,\|K+L\|_F\le C(n,p)\max|\text{cell discrepancy}|.
\]
A binary alternative uses the baseline and singleton and doubleton rejections amongst the $n-1$ nonanchor sites. Singleton outputs give $k_i k_i^\top$ for $k_i=Ke_i$, and doubletons give their symmetric cross products since the corresponding two-site form has nonzero off-diagonal. $K\sqrt\pi=0$ supplies the missing anchor column. These $1+n(n-1)/2$ settings control the same product. The baseline and the $n-1$ nonanchor singleton masks already cover every edge and recover all squared edge currents, hence the entropy profile with Lipschitz absolute error on the positive class (the flux entropy is smooth in squared current, including at zero). Constants are not uniform as $p\downarrow0$.

\paragraph{Which statistical costs are comparable?}
With independent pairs and fixed dimension these bounds give $O(\varepsilon^{-4})$ records for orbit accuracy $\varepsilon$; away from zero current the product bound gives the regular $O(\varepsilon^{-2})$. Entropy on this class needs only the latter order. For a known positive reversible base and skew direction of size $t$, evenness under $t\mapsto-t$ makes unordered laws change at order $t^2$, versus order $t$ for ordered pairs. A strictly subordinate uniform mask detects this quadratic response; thus tests have orders $t^{-4}$ and $t^{-2}$ respectively. The unordered lower extends even to shrinking retentions on the iid-centred family $P_t=vv^\top+tJ$, $v=\one/\sqrt n$, $Jv=0$. Let $B=\diag b$, $\kappa=\sum b_i/n$, $F_0=I-vv^\top$. Projecting $H=W+Wvv^\top W/\kappa$ onto $F_0$ gives operator norm at most two, while $(I-vv^\top W)^{-1}F_0=F_0-vv^\top B F_0/\kappa$ has norm at most $1+\sqrt n$. The symmetric resolvent increment is consequently a power series in $t^2$ with uniformly bounded derivative. Each positive cell has null mass proportional to $b_i b_j/\kappa^2$ and its change from $t$ to $t+h$ is bounded by $C b_i b_j h(2t+h)/\kappa$. For small $t,h$ the alternative mass remains comparable to the null. Summing the squared changes divided by mass gives per-record KL at most $C\kappa^2 h^2(2t+h)^2$. Adaptive independent-pair lower bounds follow by the chain rule. No analogous lower is inferred just from dependent-stream concentration.

For the ring of Proposition~\ref{prop:ring} the testing order for independent masked pairs with retentions bounded below is instead $\Theta(n^2)$. A pair path can detect a relative sign only by traversing both biased regions; conditional reversal cancels the other paths including the symmetric endpoint retentions and internal rejections. Without a reset such a path spans a corridor of linear length before acceptance (geometric tail). With a reset, each new section starts uniform; two specified triangle regions cost two factors $O(1/n)$, and geometric gap lengths have bounded second moment. The resulting per-pair TV bound is $O(n^{-2})$, even with adaptive masks. For the upper one may reject only the two inner triangle sites $1,b$, with a common nonzero rejection $w<1$, and inspect the outer endpoints $0,b+1$. In the two-site intermediate matrix $(I-W P_{\{1,b\}})^{-1}W$ the off-diagonal is a positive constant times $1/n$ (their only connecting step is a reset). In the symmetrized endpoint probability the product of the two incident skew weights changes sign, with factor $1/n$ from stationary normalization. This cell has mass and gap of order $n^{-2}$; its frequency separates the known alternatives in $O(n^2)$ pairs by its variance. This assumes a known labelled geometry, not a procedure for learning arbitrary networks.

\section{Photon events, physical time and strict histograms}
Consider an irreducible finite row generator $Q$ with stationary probabilities $\mu$. Photons are conditionally Poisson at rate $r_i>0$ in state $i$, do not move the state, and are independently accepted with calibrated retention $b_i>0$. In this section the label \emph{resolves} the physical state. Put $k_i=b_i r_i$, $R=\diag k$, $\lambda=\mu k$, and let $\alpha_i=\mu_i k_i/\lambda$ denote probabilities at a typical accepted photon. The event chain and Laplace-weighted next-event kernel are
\begin{equation}\label{eq:timing}
 P=(R-Q)^{-1}R,\qquad G_s=(sI+R-Q)^{-1}R .
\end{equation}
Integrate the density $e^{(Q-R)t}R$. The event chain is strictly positive even if $Q$ is sparse. Only event labels, however many are collected, leave a row-clock ambiguity: every positive diagonal $R'$ gives $Q'=R'(I-P^{-1})$, with recalibrated stationary occupancy. If the total rate is independently given, $\diag(\mu)Q=\lambda\diag(\alpha)(I-P^{-1})$ determines flux from an oriented event kernel, not separate dwell rates.

\paragraph{Different passive continuous-time instruments.}
Equidistant pulses see $P=e^{\delta Q}$. Dividing total sampled entropy by $\delta$ gives a lower bound on the state-path entropy rate by data processing. Along dyadic subdivision this increases to the rate on bidirectional support (expand $P=I+\delta Q+O(\delta^2)$; pairs connected by several jumps give vanishing contributions). This is not an edgewise inequality. Starting in the stationary law, equally bright Poisson photons of rate $r$ with an independent exponential shutter of rate $s$ give, conditional on their count, the event transition $P(z)=z(zI-Q)^{-1}$, $z=r+s$. The gaps between competing events have rate $z$ independent of event type. The length-two and length-three bag inverses give the edge flux sum and the product of the transition probabilities. These are rational functions in $z$ of numerator/denominator degrees at most $2n$. At $4n+1$ different settings equality therefore implies identity, recovering the intrinsic edge flux sum and product by their leading $z^{-1},z^{-2}$ limits. No well-conditioned extrapolation is implied. A known independent, full-column-rank reporting channel (columns indexed by true labels) can be undone on each symmetric tensor power with a left inverse; a deficient channel need not be invertible. This post-detection optical model is not a state-selective gate operating on misclassified labels.

An ideal range detector instead reports the set of all sites visited in a fixed time. Let $y_A(t)$ be the probability of no visit outside $A$. From two durations $T,2T$, singletons give $\mu_i=y_i(T)^2/y_i(2T)$ and exit rates $d_i=T^{-1}\log[y_i(T)/y_i(2T)]$. On the pair $i,j$, put $y_l=y_{ij}(lT)$, $x=(d_i+d_j)/2$, $u=(d_i-d_j)/2$. For the killed two-state matrix $M$, $y_l=(\mu_i,\mu_j)e^{lTM}\one$. Cayley--Hamilton gives
\[
 2e^{-xT}\cosh(Tv)=(y_2+e^{-2xT}y_0)/y_1,\qquad v^2=u^2+q_{ij}q_{ji}.
\]
The nonnegative root is unique. With $S_{ij}=\mu_i q_{ij}+\mu_j q_{ji}$, the off-diagonal sum follows from
$e^{xT}y_1=y_0\cosh(Tv)+[S_{ij}-u(\mu_i-\mu_j)]\sinh(Tv)/v$ with the continuous value at zero. This requires seeing every visit. Means and covariances of occupation at a single exposure are weaker. For instance a three-state ring with rates $4,1$ at $T=0.8$ has the same first two occupation moments as a reversible ring of rate approximately $2.73252$. By circulant diagonalization the centered covariance is determined by $\Re(1/z-(1-e^{-Tz})/(Tz^2))$ with $z=3(a+b)/2+i\sqrt3(a-b)/2$, a value attainable at real $z=3r$. The entropy rates differ.

\subsection{One bit calibrates the row clocks}
After each accepted photon, arm a fresh exponential timer at a known rate $s>0$. On the next photon record whether it arrived before timeout. The timer never discards a photon. Keep all-pair and hit-pair symmetric matrices $U,U_s$, each divided by the number of \emph{all} intervals. Put $V=\diag(\sqrt\mu)$ and $L=VQV^{-1}$. Then $U\one=\alpha$ (viewed as a column), and
\begin{equation}\label{eq:bright}
 U_s=\lambda^{-1}RV\sy[(sI+R-L)^{-1}]VR,\quad
 U_s h=\alpha,\quad
 k_i=s/(h_i-1).
\end{equation}
Indeed $L\sqrt\mu=L^\top\sqrt\mu=0$, so both resolvents applied to $(R+sI)\sqrt\mu$ give $\sqrt\mu$. The symmetric part of $-L$ is positive semidefinite by the stationarity Dirichlet form. The symmetric part of an inverse equals the congruence of the symmetric part by the inverse, whence $U_s>0$. Thus $\lambda=(\sum_i\alpha_i/k_i)^{-1}$, $\mu_i=\lambda\alpha_i/k_i$ and $r_i=k_i/b_i$. A normalized distribution \emph{conditional on} a hit would not yield this solve.

\begin{theorem}\label{th:tag}
Two strict tagged population histograms at the same fixed oscillator identify the generator up to stationary reversal. Use half retention first and select the second positive mask from the first histogram. One suffices at skew rank at most two, hence for $n\le4$. One cannot suffice universally for $n\ge5$ with unknown positive brightnesses, even with a complete within-pair time law. For $n\ge6$ no pair of preprogrammed positive masks is universally sufficient. For a fixed physical model an alternative is one continuous random colour mask, one prespecified timer and a further independent continuous random timer at that mask, with almost-sure success.
\end{theorem}
\begin{proof}
After \eqref{eq:bright} write $(R-L)^{-1}=S+K$, symmetric plus skew. $S$ is measured from $U$, positive definite and entrywise positive. For a positive diagonal increase $D$ of the intensity-plus-timer, normalize the appropriate pair table by the \emph{new} stationary rate and intensities using \eqref{eq:bright}. Its value $T_D=\sy[((S+K)^{-1}+D)^{-1}]$ gives
\[
 C_D=(D-DT_DD)^{-1}-D^{-1}-S=K H_D K^\top,\qquad H_D=(D^{-1}+S)^{-1}.
\]
This is the Woodbury identity applied before symmetrization. At $D=sI$ the range of $C_D$ gives $E=\operatorname{im}K$. It is proper since $K R\sqrt\mu=0$. On a two-plane a real skew rotation is determined up to sign by its scale. In higher rank whiten its input and output on $E$ with $H_{sI}|_E$ and $C_{sI}|_E$, as in Theorem~\ref{th:settings}. The residual orthogonal matrix transports the two \emph{known} forms $A(\Delta)$ and $A(\Delta+sI)$ to the two measured conjugates, where $A(D)=F^\top H_D F$ for a known full-column-rank frame $F$ with its input whitening. Scalar joint commutant implies uniqueness up to sign. Here $\Delta_{ii}=r_i(b_i'-1/2)$ may range in an open positive box.

We give details why a pair constrained by one oscillator can succeed. A generic $A(D)$ has simple spectrum since $H_{\eta D}=\eta D+O(\eta^2)$ and independent rows of $F$ can be switched on in order. For generic $D_0$, the entire curve $A(D_0+xI)$ has scalar real commutant. To see this, set $B=S^{-1}+D_0$, $N=S^{-1}FF^\top S^{-1}$. $N$ is nonscalar (intermediate rank), and $S^{-1}$ has connected off-diagonal graph, since otherwise $S$ is block diagonal. For connected symmetric $C$ and fixed nonscalar symmetric $N$, generically $C+D_0$ has simple eigenvalues and all off-diagonal matrix elements of $N$ in its eigenbasis are nonzero. Here is a proof of the latter assertion. At widely separated coordinates label the simple eigenvalues by sites. In the complex diagonal family $\diag(a)+\eta C$ the sheets of each neighbouring pair $i,j$ can be interchanged: move $a_i$ close to $a_j$, avoiding other sites, put $a_i=a_j+\eta z$, $\lambda=a_j+\eta u$ and absorb diagonal offsets into $a$. Schur complementation of the other sites gives the limiting equation $u(u-z)-C_{ij}^2=0$. At $(u,z)=(\mathrm i C_{ij},2\mathrm i C_{ij})$ (here the imaginary unit multiplies the edge weight) this equation has a simple branch point, since its $z$ derivative and second $u$ derivative are nonzero. The implicit function theorem on the equation and its $u$ derivative preserves this branch point for small $\eta$. A loop about it interchanges just the two sheets. The other roots stay isolated; approach and return paths avoid the finitely many discriminant roots. A finite spanning tree of such transpositions generates all permutations. If $\tr(\Pi_i N\Pi_jN)$ vanished identically on one sheet it would vanish for every off-diagonal pair, forcing $N$ to commute with all $C+D_0$. Independent diagonals force $N$ diagonal, connectivity then scalar. The product over pairs is a nonzero symmetric rational function of the simple roots; clearing powers of the discriminant gives a nonzero polynomial exceptional set. Rescaling the diagonals removes the auxiliary $\eta$. This proves the claim in every real open box.

For the simple eigenvectors $u_i$ of $B$, the poles of
\[
 A(D_0+xI)=F^\top S^{-1}F-F^\top S^{-1}(B+xI)^{-1}S^{-1}F
\]
have residues $-p_i p_i^\top$, $p_i=F^\top S^{-1}u_i$. These span by their vectors and are pairwise nonorthogonal by the preceding test. Any matrix commuting with every residue acts by one common scalar. Choose $D_0$ satisfying this and simplicity. On a simple tail of the rational symmetric curve its ordered spectral projectors have limits at infinity: each entry is bounded and semialgebraic. If both samples at $x,x+s$ had nonscalar joint commutant for unbounded $x$, some pair of proper sums of projectors would match on an unbounded semialgebraic set, thus on a tail. Their limits force identical index sets, so the sum would be periodic on the tail. Iteration to its limit makes it constant, contradicting the scalar common commutant by rational continuation. There is consequently a nonzero commutator rank minor at fixed $s$, hence a passing $\Delta$ in any admissible box. Clearing each row's determinant denominator, the minor has degree at most $n(h^2-1)$ for $h=\dim E$. More than this many grid levels in each coordinate suffice, entirely offline. Undo the whitening and $L=R-(S+K)^{-1}$.

For the one-mask obstruction fix $b$ and choose $r_i=c/b_i$. At uniform equilibrium drift $Q_0=\gamma(vv^\top-I)$, perturb by small rotations $J_1\pm J_2$ on orthogonal two-planes in $v^\perp$. Here $v=\one/\sqrt n$. Symmetric resolvents and even the symmetric gap densities match term by term since the drift is scalar on the two planes. The two perturbations are not overall transposes. For a second fixed mask the symmetric drift at that mask has an orthonormal eigenbasis. Choose two disjoint spans of three of these eigenvectors, with a two-plane in each perpendicular to $v$. The resolvent preserves the larger spans and all mixed rotation products vanish at the second mask too. Small rotations preserve positive off-diagonal physical rates. This leaves $n=5$ open for two fixed masks.

For the random alternative write $-L=C+J$, with symmetric $C$ and skew $J$. At one mask the brightness solve calibrates $R,\mu$; the normalized full Laplace curve has inverse $xI+R+C+J(xI+R+C)^{-1}J^\top$. Its constant term at infinity fixes $C$ and its next coefficient gives $JJ^\top$. If $J\ne0$, $JJ^\top$ is nonscalar with nontrivial nullspace. The diagonal mixing argument for connected $C$ and nonscalar $JJ^\top$ gives simple $R+C$ for almost every mask, with every off-diagonal entry of $JJ^\top$ nonzero in that basis. Each pole residue gives $(Ju_i)(Ju_i)^\top$ there. Their inner products are known from $J^\top J=JJ^\top$, so the signs synchronize. Thus almost surely the whole curve determines the orbit. Already the two symmetric tables at one prescribed $s$ leave only finitely many candidates for almost every mask: the nonzero skew speeds in the normalized square split by a flag of nonsingular coordinate skew blocks, as in the discrete case, here varying the physical diagonal of the symmetric drift in the equivalent pencil (details just below). Each wrong candidate must differ at all but finitely many new rates by rationality. One independent continuous rate excludes them. A compact box of settings with a small rank-four true current can leave a non-reversal competitor at every individual single timer; a partial plane flip preserves the square and, for sufficiently small currents, physical positivity.
\end{proof}
For the finite-candidate step in the last paragraph, the two inverse symmetric tables are, in physical normalized coordinates, $Z_0=A+J A^{-1}J^\top$ and $Z_s=sI+A+J(sI+A)^{-1}J^\top$, $A=R+C$. Equivalently $S+K=(R-L)^{-1}$ and the measured square is $(H_{sI}^{1/2}K H_{sI}^{1/2})(\cdot)^\top$. In the fixed physical coordinates of the true generator the nonzero squared speeds of the latter are obtained from the eigenvalues of an explicit diagonal-dependent pencil. Indeed choose a positive diagonal $T$ for which $TJT$ has distinct nonzero frequencies, by the nested nonsingular blocks in Theorem~\ref{th:settings}. Put $R=\tau T^{-1}$. Expanding the inverse at large $\tau$ gives $\tau^2K\to -TJT$ and $H_{sI}\to sI$. This exhibits splitting somewhere. The characteristic polynomial of $KH_{sI}$ is rational in the intensities and has the fixed nullity of $J$; the discriminant of the remaining polynomial in the squared frequency is therefore not identically zero in any physical open box. The distinction between a fixed model and one universal random realization is essential.

\subsection{Noisy and dependent histograms}
Fix $n,s$ and a compact subset of the irreducible positive-brightness physical models. Upper bounds below need not be uniform as a model approaches a reducible or dark limit. Independent typical-interval pairs, or two consecutive blocks of overlapping pairs on one trace, permit reversal-orbit error $\varepsilon$ at fixed confidence with $O(\varepsilon^{-4})$ accepted intervals in the two settings of Theorem~\ref{th:tag}. A common boundary event is allowed. The mask and oscillator for the next block are set before its first interval. There is neither a burn-in requirement nor permission to look inside a partly completed block.

Here are the stability details. Let $W=H_{sI}^{1/2}$, $J=WKW$, $A_0$ the covariance $JJ^\top$ of a nearest first-law model, and
$M_l=W^{-1}H_{\Delta+lsI}W^{-1}$, $l=0,1$, at that anchor. If two candidate models fit both laws to cell error $\eta$ and the anchor fits the first law, ordinary smooth whitening on this compact class gives
\[
 \|JJ^\top-A_0\|,\ \|J'J'^\top-A_0\|,\ 
 \|JM_lJ^\top-J'M_lJ'^\top\|\le \delta=C\eta.
\]
The measured $J,J'$ each use their own whitening; replacing their $M_l$ by the common anchor changes outputs by $O(\eta)$. There is no inversion of the current here. Form groups of positive anchor speeds by breaking at successive ratios exceeding two. Within a group the speeds lie in $[a,2^n a]$. For every such orthogonal decomposition choose one admissible mask making the paired forms have scalar commutant on each group and on each two-group sum, by the preceding compressed-form argument. Each is a proper polynomial exceptional set. A finite coordinate grid hits their common complement (bound the total degrees of the product of finitely many minors, uniformly in dimensions). Maximize the minimum of the commutator singular value on trace-zero matrices within each group and $\max_l\|P_iM_lP_j\|_F$ across each pair. Each margin can be made positive. Compactness of all possible frames, anchors and their finitely many dimension patterns gives a common margin $\gamma>0$, including for arbitrarily small anchor speeds.

In a basis of $A_0$ with speeds $p_u$, $[JJ^\top,J]=0$ gives
\[
 |p_u^2-p_v^2|\,|J_{uv}|\le\delta\big(\sqrt{p_u^2+\delta}+\sqrt{p_v^2+\delta}\big).
\]
For a group with $a_i\ge T\sqrt\delta$, leakage from the group is $O_n(\delta/a_i)$ because adjacent groups are separated by a factor two. Below this threshold the entire unresolved tail has norm $O_n(T\sqrt\delta)$ by the first covariance bound. On a resolved group its skew blocks $X,Y$ for the two candidates have minimum singular value at least $a_i/2$ (subtract the squared leakage) and norms $O_n(a_i)$. Each of the three compressed outputs for $I,M_0,M_1$ differs by $O(\delta)$. The polar factor of $X^{-1}Y$ is within $O(\delta/a_i^2)$ of that matrix and commutes with both forms to this accuracy. The commutator margin implies it lies within $O(\delta/(a_i^2\gamma))$ of a scalar, hence of one sign. Thus $Y=e_i X+O(\delta/a_i)$. On two resolved groups take a cross block $N_{ij}$ with norm at least $\gamma$. Its output $X_iN_{ij}X_j^\top$ has norm at least $\gamma a_i a_j/4$. Errors after discarding leakage and substituting the two signs are at most
\[
 C\delta(1+a_i/a_j+a_j/a_i)+C\delta^2/(a_i a_j).
\]
After division by $a_i a_j$, choose $T$ large to exclude opposite signs. This directly couples every pair, without passing through a weak group. The common sign, block errors and tail give $\min_\pm\|J\pm J'\|_F\le C\sqrt\eta$. A nearest physical fit to both laws therefore has the same bound for $Q$ up to reversal. Calibration of $r,\mu$ is instead Lipschitz in $\eta$. The finite menu and constant need not be practicable.

For independent pairs the cell error is $O(N^{-1/2})$ at fixed confidence by Hoeffding. For one trace, the event chain at any chosen mask has a uniform minorization on the compact envelope. For a bounded interval reward $g$, solve $(I-P)h=\E[g\mid X]-\E_\alpha g$ by summing centred powers. Oscillation of $h$ is uniformly bounded. The sum of centred rewards is a bounded-difference martingale plus the bounded endpoint correction. Azuma gives the same fixed-confidence order from any entrance, also for the second block conditionally on the first. Active acquisition time has a corresponding upper tail dominated by waiting for accepted events at the least positive intensity, apart from processing and switching time.

For the following lower bounds the block length is fixed by its start, total event budgets are capped, and the block count means the number of histogram exports, not the number of distinct masks. The two hypotheses share the entrance law. The lower on suitable near-equilibrium classes is not an iid approximation. Let $Q_u,Q_{-u}$ be a smooth stationary reverse pair about $Q_0$, differing by skew current of size $u$. At bounded calibrated settings all marked transition cells and their derivatives have uniform bounds, with positive lower mass. In an independent pair, reversal erases the linear term, so the KL against $0$ is $O(u^4)$. For a block of dependent intervals enrich the observation as follows. From its starting state, decompose the marked chain into first-return excursions, completing the last beyond the cutoff if necessary. Reveal each complete excursion only up to reversal. Its probability at $u$ relative to $0$ is $(w_u+w_{-u})/(2w_0)$, since stationary reversal telescopes around the return. A length $l$ has geometric tail by minorization; Taylor's bound on its log weight gives deviation from one at most $Cu^2(l+l^2)e^{C|u|l}$. Its chi-squared divergence is $O(u^4)$ by the geometric tail. Against $-u$ the class laws coincide exactly. Stop at first total return length at least the block size, and reveal the orientation of just the final excursion. This recovers its partial histogram and terminal state, sufficient for the next chosen setting. Its conditional log odds are $O(|u|l)$ so the orientation costs $O(u^2l^2)$ against zero or the opposite sign. The last length is length-biased: for nonnegative $g$, $\E g(L_*)\le\E[Lg(L)]$, by summing over the at-most-one renewal at each possible preceding event index. The third moment is bounded. The chain rule therefore gives $C(Mu^4+Bu^2)$ against equilibrium with $M$ total intervals in $B$ blocks, and $CBu^2$ against the opposite direction. The latter comparison for a fixed admissible nonreversible generator and its reverse has bound $C_QB$ (bounded per-step log odds and geometric tails). A fixed number of such histograms cannot consistently infer this arrow, even though finite, switched histogram laws need not coincide. For a fixed number of blocks and $u\asymp\varepsilon$ testing the equilibrium against the perturbed orbit requires order $\varepsilon^{-4}$. Neither an arbitrary set of continuous-time measurements nor every compact subclass shares this lower bound.

\paragraph{The price of destroying adjacency.}
If unordered edges are stored in sequence, a loop or any two distinct consecutive edges orient the shared vertex; propagation determines all labels. The only ambiguity is a completely alternating single nonloop edge. With a positive compact event kernel the latter can be treated as a negligible exceptional event on a long record. More economical, keep for each oriented chord $i\to j$ outside a fixed spanning tree the motif $m_{ij}=\Pr(\{i,i\},\{i,j\})=\alpha_iP_{ii}P_{ij}=U_{ii}P_{ij}$. It determines the skew directed event flux there, and zero divergence recovers tree currents by deleting leaves. The unconditioned and hit tables calibrate $R$, then $Q=R(I-P^{-1})$. The divisions and tree solve are regular on the compact class. The preceding concentration applied to pairs of adjacent intervals gives root-$N$ accuracy, sharp on a varying positive scale family. For $d=(n-1)(n-2)/2$ continuous extra real population summaries the chord count is minimal among fixed continuous panels added to reversal-even baseline data: vary a divergence-free current on a small sphere $S^{d-1}$ about a positive reversible chain. Antipodal points are reverses. Any $k<d$ continuous summaries agree at some antipodes by Borsuk--Ulam. This counts population values, not memory bits or adaptive encoding.

\section{When labels do not resolve the state}
Identifiability for fully timed Markov-modulated Poisson observations is classical \cite{ryden}. Buchholz, Kemper and Kriege \cite{bkk} use marked interarrival moments for finite arrival-process models; the data below contain neither those moments nor the gap lengths themselves. Here the retention $b>0$ is known and uniform. At each accepted photon the detector sees one mark from a row of an unknown stochastic optical matrix $E$ with $m$ columns. This very same mark is used at both ends of its adjacent gaps. Neither two independent draws at a shared photon nor re-sorting the adjacent edges produces the data studied below. Let $D_y=\diag(E_{iy})$. With $s$ fixed, the chronological step matrices indexed by a bit and terminal colour are
\[
 T_{1y}=G_s D_y,\qquad T_{0y}=(P-G_s)D_y .
\]
Figure~\ref{fig:record} illustrates how the shared colours are used. These are edge emissions; the bit is not an independent emission from the final state. A reset refers to the timer, not the kinetic chain.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/record.pdf}
\caption{Different exports from shared photon endpoints (schematic). A fresh timer is compared to each gap, even though the event colours at shared endpoints are not redrawn. A strict histogram retains multiplicities only. If a first colour loop serves as a guard, the following edges can be oriented and counted as a chronological word. The short word shown illustrates decoding; Theorem~\ref{th:word} uses $2n$ consecutive edges and normalizes by \emph{all} windows.}\label{fig:record}
\end{figure}

\begin{theorem}\label{th:word}
Suppose the hidden order is at most $n$. On a stationary typical-photon stream form a window of $2n$ consecutive folded endpoint pairs. If the first is a colour loop, count the word of bits and terminal colours of the following $2n-1$ gaps. Otherwise add zero. Normalize by all windows. This population table has precisely the distinguishing power of the entire stationary law of actual adjacent gap lengths and colours. If all joint signatures $(k_i,E_{i:})$ are distinct, it recovers $Q,r,\mu,E$ up to a common permutation at the same physical order, or among models with distinct joint signatures. An order bound by itself cannot exclude a larger model with redundant states. At a positive kinetic interior, two identical signatures admit a continuum of physical alternatives with the same entire timed law.
\end{theorem}
\begin{proof}
The first loop fixes a reported colour (not a hidden state). In succession the unordered endpoints and the preceding report determine the next report. Write $T_w$ for the product on a word. The recorded mass is $f(w)=\beta T_w\one$ with $\beta=\sum_y\alpha D_yP D_y$, not the stationary row $\alpha$. Its entries satisfy $\beta_i\ge\alpha_iP_{ii}\sum_y E_{iy}^2>0$. Shorter masses follow by summing extensions. For one colour no guard is needed.

Let $V_0=\operatorname{span}\{T_v\one\}$ and $N_0=\{x\in V_0:\beta T_ux=0\ \forall u\}$. Both are invariant under each step. Starting from the empty word, a span that ceases to grow has stabilized. Hence prefix/suffix lengths at most $n-1$ suffice to reach row/column rank $d\le n$. Select an invertible $d\times d$ minor $M=(f(uv))_{u\in I,v\in J}$ of their Hankel matrix. All entries of $M_z=(f(uzv))$ are observed. In the pivot row basis $M_zM^{-1}$ represents $T_z$ on $V_0/N_0$, $t=(f(u))_{u\in I}$ the terminal vector, and $a=(f(v))_{v\in J}M^{-1}$ the entrance row. Indeed $M=AC$ and $M_z=A[T_z]C$ factor through the quotient in any basis. This is the usual finite observable representation \cite{jaeger}; it requires no positive hidden realization of dimension $d$.

In this \emph{same} basis sum step matrices to get $P$ and $G_s$ (henceforth symbols denote induced operators). Both were invertible before restriction, and an invertible map preserving finite-dimensional $V_0,N_0$ preserves them by its inverse too. We obtain
\begin{equation}\label{eq:interpolate}
 D_y=P^{-1}(T_{0y}+T_{1y}),\quad R^{-1}=(G_s^{-1}-P^{-1})/s,\quad
 G_xD_y=(P^{-1}+xR^{-1})^{-1}D_y .
\end{equation}
Thus the quotient predicts every Laplace-weighted step $x\ge0$. The correct typical-event entrance is $a_*=\lim_{j\to\infty}aP^j/f(\varnothing)$ by positivity of the uncompressed $P$. Between $a_*$ and $t$ multiply the steps in \eqref{eq:interpolate} with a different $x$ for each adjacent interval. To include the initial colour $y_0$, prepend $P D_{y_0}$: its gap is marginalized (Laplace argument zero), and the entrance is stationary. The resulting multivariate Laplace transforms identify the joint measures. Conversely the full law generates the independent clocks and the counts. This does not simulate true timestamps conditional on an observed bit path.

On the hidden space the algebra generated by $R^{-1},D_y$ contains each coordinate projector if signatures are distinct: interpolate a separating real linear contrast of their joint diagonals. Hence the reachable column span contains every coordinate by applying projectors to $\one$, and the row span contains each coordinate by $\beta_i>0$. In the data basis the columns $\Pi_i t$ of the spectral projectors give actual, scaled images of those axes. This fixes the basis up to permutation, giving $P,E,R$, then $Q=R(I-P^{-1})$ and $\mu_i\propto\alpha_i/k_i$. This works with one colour if all brightnesses are distinct. It does not rule out redundant larger replicas. Conversely, mix two equal-signature coordinates by a small nonpermutation invertible change $C\one=\one$ that commutes with $R,D_y$. Conjugating $Q$ and changing the entrance row preserves every transform product; strictly positive off-diagonals stay positive. For instance vary the stationary weights inside the pair by a small nontrivial row-stochastic mix. Since the other stationary coordinates are positive, a continuum of distinct occupancy vectors up to finite permutations results.
\end{proof}

\paragraph{Reduced optical interfaces.}
If all optical rows are distinct, the unmarked steps $P D_y$ alone give the same projector argument for $E,P$. For a word $w=y_1\cdots y_\ell$, prefix masses in a terminal-hit table $h(w)=\beta (P D_{y_1})\cdots(P D_{y_\ell})u$, $u=G_s\one$, recover $u$ by the selected prefix row solve, with no marked future flank. Then $k_i=su_i/[1-(P^{-1}u)_i]$. Conditional on already knowing $E,P$, $n$ such independent timed values suffice; an open $n$-dimensional family of row clocks shows fewer continuous scalar outputs cannot guarantee recovery.

When $E$ has full row rank an even shorter optical window suffices. From two successive folded edges a triple of colours is determined unless the two edges are the same nonloop $\{a,b\}$. In either possible alternating triple the two directed increments consist of one $a\to b$ and one $b\to a$. The directed bigram law is therefore half the expected directed counts by stationarity, and $p_{aba}=F_{ab}-\sum_{c\ne a}p_{abc}$ completes the ambiguous cells. This unfolding holds for any stationary colour process. Slices $M_j=(p_{ijl})_{i,l}$ then factor as $A D_j C$, $A=E^\top\diag(\alpha)P$, $C=PE$. An invertible rank-$n$ pivot of $\sum M_j=AC$ gives simultaneous conjugates of $D_j$ by taking shifted slices times the pivot inverse. A generic linear contrast separates rows, and the diagonal values give $E$. Using a right inverse of $E$ gives $\diag(\alpha)P$ from the directed bigram. The same right inverse undoes the optical congruence on the unlinked symmetric hit table; apply \eqref{eq:bright}. This uses classic full-rank HMM algebra \cite{gassiat,alex}. Without stationarity the alternating triple can remain ambiguous. Stationarity of unmarked words does not license stationarity conditional on a timer hit.

To see what an \emph{isolated} pair loses, even measure oriented endpoints and all within-pair times. Put $g_i=\sqrt{\mu_i/\lambda}$, $h=Rg$, $T=\diag(h)E$, $B=\diag(g)(R-Q)\diag(g)^{-1}$. Then $F_x=T^\top(xI+B)^{-1}T$ is the oriented pair transform and $Bg=B^\top g=h=T\one$. If $T$ has full row rank, compress to the column space of $T^\top$ with orthonormal frame $U$ and $T_c=TU$. Then $H_x=U^\top F_xU$ satisfies $H_x^{-1}=H_0^{-1}+xT_c^{-1}T_c^{-\top}$. So $F_0,F_s$ give the complete pair curve, but only up to the ambiguity $(T,B)\mapsto(OT,OBO^\top)$ for an orthogonal $O$: equality of slopes gives equality of the Gram matrices, and the intercept determines $B$ in that frame. Small such changes at a strictly positive interior still have positive $g,h$, nonnegative $E=\diag(h)^{-1}T$ and valid generator, with $k_i=h_i/g_i$, $Q=\diag(g)^{-1}(R-B)\diag(g)$. Thus full individual-gap distributions need not identify the model. Even the pair interpolation fails without the rank hypothesis: one-colour two-state models $(k_1,k_2,q)=(1,3,1)$ and $(1,29/10,218/1131)$ with symmetric switching have common hit probability $19/28$ at $s=1$, but $12/23$ and $95879/183479$ at $s=2$.

\paragraph{How many counters?}
Let $L=2n-1$ and $p=n(n+m-1)$ physical parameters. The raw word table has $(2m)^L$ cells; it is not necessary to store that many in order to distinguish laws. For position-specific weights in $(0,1)$ accumulate products of their entries along guarded words. The inner product of any nonzero word vector $z$ with this rank-one tensor is a nonzero polynomial in the weights, because distinct words correspond to distinct monomials. The attainable rational word map has semialgebraic image of dimension $\le p$, and its normalized nonzero secants have compact closure on the unit sphere of dimension $\le2p$. Each weight vector annihilating a given secant loses at least one dimension. For $J>2p$ independent weight vectors the bad incidence set projects to a set of measure zero in weight space. Avoiding the compact secant closure gives a positive minimum gain. Hence $2p+1$ fixed position-product counters generically suffice \emph{simultaneously} for the model class, by a secant-dimension argument of the kind in \cite{breiding}. Conversely $p$ continuous real outputs are necessary on an identifiable full-dimensional interior by dimension. This does not certify convenient weights, bits of memory or a cheap inversion.

On a compact separated-signature class the inverse has a finite cover by well-conditioned Hankel pivot and projector charts, so word-table errors yield Lipschitz parameter errors modulo permutation, likewise for a fixed good sketch. A finite-trajectory confidence set uses windows of $W=2n$ gaps. For $N$ gaps, put $M=N-W+1$, $K=\lfloor M/W\rfloor\ge1$ and $\delta=n\min P_{ij}>0$ over the compact class. The augmented boundary state (hidden site, reused colour) minorizes $\delta$ times the measure $E_{jy}/n$. Split the sliding rewards by start residue modulo $W$. The bounded Poisson-equation martingale argument on the block chain has endpoint correction at most $1/\delta$ and increments bounded by $1+1/\delta$. A union bound yields simultaneous error at most
\[
  (\delta K)^{-1}+(1+\delta^{-1})\sqrt{2\log(2WJ/\beta)/K}
\]
with failure probability $\beta$ for $J$ unit-bounded counters. Corrupting $a$ already-segmented labels and $c$ bits adds at most $[(W+1)a+Wc]/M$. On the good event the set of all envelope models whose predictions lie within this radius of the measured counters contains the true model. A strictly positive scale subfamily requires $\Omega(\varepsilon^{-2})$ events for fixed-confidence physical recovery: revealing all jumps, types and waits up to the $N$th photon under $(Q,R)$ and $(cQ,cR)$ changes only exponential waiting rates. With $p_* = \min_i k_i/(k_i-Q_{ii})$, there are at most $N/p_*$ waits in expectation. Their total KL is at most $N(c-1-\log c)/p_*$. Choose $c-1\asymp\varepsilon$ and test. Compact margins need not survive signature collisions.

\section{Random clocks, hard gates and near-invisible transitions}
Set $A=R-Q$, with spectrum in the right half-plane. Rearm a known independent nonnegative timer $T$ at each event, emitting a late bit on $\tau>T$. For $\phi(z)=\E e^{-zT}$, the late kernel is $\phi(A)P$, with multiplication in that order. The Hankel proof now determines $\phi(A)$ and $P$ on the observable quotient. If $\phi$ is holomorphically one-to-one on a common open spectral region, invert it by analytic functional calculus, including derivatives on Jordan blocks. Invariant subspaces pass to the inverse by polynomial interpolation on finite spectra. Then $R=AP$ and $(xI+A)^{-1}R D_y$ give the entire timed observable law as before.

A fresh, unreported mixture of exponential rates $s>0$ has $\phi(z)=\int s/(s+z)\,\dd\nu(s)$, injective throughout the right half-plane. Its negative divided difference is $\int s/[(s+z)(s+w)]\,\dd\nu(s)$, nonzero because same-sign imaginary parts give one strict sign of the imaginary part and opposite signs give positive real part. The real-real case is positive. This is consistent with classical Stieltjes univalence \cite{thale}. Gamma timers with fixed shape $0<a\le2$ also work there by the argument range of $(1+z/s)^{-a}$. The clock law is fixed and independently redrawn per gap; replacing a random rate by its mean is incorrect. For finite mixtures the word map stays rational so the compressed counter proof applies. Matrix-exponential aliases are classical \cite{alias}. Random observation times can help distinguish continuously evolving models when the state itself is sampled \cite{duffie}; here neither the hidden state nor the sampled duration need be reported. For a hard deadline $d$ the principal logarithm works on $|\Im\operatorname{spec} A|<\pi/d$ for all admissible models; symmetrizable reversible dynamics give one such class. With distinct optical rows, even without that bound, the unmarked word basis already determines $P,E$. Then $\phi(A)$ is known in physical coordinates. Its Perron vector $v>0$ and eigenvalue $h$ give the Perron eigenvalue $a$ of $A$ by $h=\phi(a)$ on positive reals, so $k_i=a v_i/(P^{-1}v)_i$. This applies to any finite proper nonnegative timer with $\Pr(T>0)>0$, even a single fixed deadline.

\begin{proposition}\label{prop:grid}
Without a priori speed or colour separation, jointly recorded, incommensurate hard deadlines retain the timed observable law. Every finite bank of commensurate deadlines admits two strictly positive physical three-state, one-colour models with the same stationary photon-rearmed bin-sequence law, one-gap survival curve and mean intensity, but different joint gap laws.
\end{proposition}
\begin{proof}
From registered tail kernels in the same data realization recover each $e^{-d_j A}$. Products and inverses give the semigroup on the additive group generated by the $d_j$. A dense group gives positive times $t\downarrow0$, hence $A=\lim_{t\downarrow0}(I-e^{-tA})/t$. The argument applies first on the invariant spaces (including negative powers), then on their quotient. It does not establish uniform numerical stability.

For the other direction use $D=\diag(1,6/5,5/4)$ and $A=DBD^{-1}$ with $B$ circulant of first row $(8,-2,-1)$. Put $R=\diag(A\one)$, $P=A^{-1}R$, $\alpha P=\alpha$, and $J=D\one\one^\top D^{-1}/3$. On its range $A$ acts as $5$; on $I-J$, $(A-19I/2)^2=-3I/4$. With $d_*=2\pi/\sqrt3$ write $l=e^{-5d_*}$, $w=-e^{-19d_*/2}$. Every tick $z d_*$ yields $l^zJ+w^z(I-J)$. Set
\[
 u=(9244/15945,-1760/1063,1)^\top,\quad
 v=(1/4,-5/4,1)^\top,\quad F=I+xuv^\top .
\]
Direct multiplication gives $F\one=\one$, $\alpha F=\alpha$, $FJ=JF=J$. Define $A_x=FAF^{-1}$ \emph{without changing $P$}. The brightness matrix in these coordinates is $C_x=A_xP$. At zero it is diagonal positive with simple eigenvalues. For small $x$ the real separated eigenvalues stay positive and the matrix with columns $\Pi_i(C_x)\one$ is near $I$ and fixes $\one$. This basis diagonalizes $C_x$ to positive $R'$; in it $Q'=R'-A'$ has zero row sums since $A_xP\one=A_x\one$, and positive off-diagonals by continuity. But
\[
 \tr(C_x-R)=\frac{x(4470294364x-5099890257)}{1913400(51256x+15945)}
\]
is nonzero for small $x\ne0$. Thus physical models differ, not just their coordinates. $F$ commutes with the two spectral projectors at every tick, giving identical bin transfer matrices (including the overflow bucket) on a common representation. Also $\alpha e^{-tA_x}\one=\alpha e^{-tA}\one$ for all $t$, so single-gap laws and intensities agree. Rescaling both rates makes the fundamental tick any prescribed positive value.

This alias does not extend to the sum of two successive exact gaps. For $x=1/1000$ the difference in their sum's Laplace transform at argument one, obtained by multiplying two kernels from \eqref{eq:timing}, is
\[
 {-538327297487521423}/{275788993452441118329600000}\ne0 .
\]
The certified positive rates in the physical basis exceed $1/2$. Thus an unordered pair of \emph{exact durations} can separate these models. Fixed external windows also need not match: by counting consecutive event triples within a window of length $t$,
$\E[(N_t-2)_+]=\lambda\int_0^t\Pr^0(\tau_1+\tau_2\le u)\,\dd u$.
The Palm sum laws differ, hence some window separates. Photon-rearmed bins are not rounded absolute timestamps.
\end{proof}
For this pair at $d=d_*+h$, $x=1/1000$, both finite marked kernels in the common representation are strictly positive near $h=0$, agree at zero and differ by $O(|h|)$. Even granting their common auxiliary event states gives $N$-step KL at most $CNh^2$. Yet differentiating the two-successive-late probability $\alpha(e^{-dA}P)^2\one$ gives difference
$(12814/731319) w(l-w)\tr(C_x-R)\ne0$ at $d_*$. The disjoint two-step frequency has exponential concentration by the positive $P^2$ boundary chain. Thus testing with errors $\le\beta\le1/4$ costs $\Theta(h^{-2}\log(1/\beta))$ events as $h\to0$, and is impossible at $h=0$. The base two-late probability is only about $1.71\times10^{-16}$. The exponent alone is not an exposure recommendation.

\subsection{The cost of forgetting which clock was used}
For one Poisson intensity, let $\theta=\log k$ range over a known interval of length $D\ge1$ and require error $0<\varepsilon\le\min(1/4,D/12)$. A common independent unreported timer gives iid Bernoulli bits with monotone $p(\theta)=1-\E\exp(-e^\theta T)$. The total variation of $g(\theta)=\arcsin\sqrt p$ as a real monotone function is at most $\pi/2$. Among $m=\lfloor D/(3\varepsilon)\rfloor$ equal subintervals there is one on which the endpoint gap of $g$ is at most $\pi/(2m)$. Their one-shot Hellinger affinity is $\cos(\Delta g)$. Tensorization and $\TV\le\sqrt{1-\mathrm{affinity}^2}$ require $\Omega((D/\varepsilon)^2\log(1/\beta))$ events for errors $\le\beta\le1/4$. A matching clock is a uniform iid choice of $M=\lceil D\rceil+1$ exponential rates on a log grid including both ends. $p_j=k/(k+s_j)$ has derivative $p_j(1-p_j)$ in $\theta$ and some node within $1/2$ gives $\sum p'_j\ge c_0=1/[4\cosh^2(1/4)]$. Invert the clipped hit fraction with Hoeffding.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clocks.pdf}
\caption{Why an unreported random schedule is not a balanced schedule. This is the exact single-emitter control at $k=3/2$ and exponential timer rates $1,2,4,8$ in common rate units. Balanced acquisition uses each rate once; independent assignment uses a uniform draw per gap, retaining no setting labels. Both redraw the exponential duration for each trial. The bars enumerate hit-count probabilities, not sampled frequencies. Neither arm uses a fixed hard deadline or tests a switching speed.}\label{fig:clocks}
\end{figure}

With exactly $T$ trials at each of the same rates, only the \emph{total} hits $Z$ need be returned. Writing $s_i$ for the assigned rate on trial $i$ (including all $T$ copies of each grid rate), the log likelihood is $\theta Z-B(\theta)$ up to data-only terms, $B=\sum_i\log(s_i+e^\theta)$, hence $B''\ge Tc_0$. Inversion of $B'$ with the exponential-moment Chernoff bound gives both error tails $\le \exp(-Tc_0\varepsilon^2/2)$. For any predetermined exponential schedule, even exposing all setting labels, $\int B''(\theta)\,\dd\theta=N$ over the real line. Averaging the KL to displacement $3\varepsilon$ over allowed starting points bounds at least one pair's KL by $N(3\varepsilon)^2/[2(D-3\varepsilon)]$. Binary testing gives the matching order $\Theta(D\varepsilon^{-2}\log(1/\beta))$. Figure~\ref{fig:clocks} compares the finite four-rate distributions. The difference is due to balanced multiplicities, not the order in which the settings are applied. This single-emitter dynamic-range calculation is not a kinetic inference theorem.

\FloatBarrier
\subsection{Weak optical contrast, including a full-timestamp lower bound}
\begin{theorem}
Fix two different positive symmetric switching speeds $q_0,q_1$ in a two-state, one-colour emitter with known $k>0$ and known brightnesses $k\pm d$, $0<d\le k/2$. Observe $N$ successive gaps from stationary photon time. For all sufficiently small $d$ the optimal number of events for both errors at most $0<\beta\le1/4$ is $\Theta(d^{-4}\log(1/\beta))$. The lower allows exact chronological timestamps. One total count of hits against independently rearmed exponential timers of any fixed rate $s>0$, or a known fixed independent mixture of positive rates, attains the upper.
\end{theorem}
\begin{proof}
Poisson output relative entropy can be expressed through mismatched causal filtering \cite{atar}. We bound the mismatch at the specified event-count stopping rule. Run both candidate filters on the same path under $q_0$. If $m$ is the conditional hidden sign for a candidate with speed $q$, its initial value is $d/k$ by Palm weighting. Its hazard is $k+dm$, the no-photon evolution $m'=-2qm-d(1-m^2)$ and its jump update $(km+d)/(k+dm)$. These follow by normalizing the two no-arrival masses, then multiplying by brightness at the event. Both preserve $|m|\le1$ even for the wrong filter. Hence with post-event means $m_j$ and the next gap $\tau$,
\[
 |m_{j+1}|\le e^{-2q\tau}|m_j|+d[(2q)^{-1}+2/k].
\]
Under truth the hazard is at most $3k/2$, so $\E[e^{-4q\tau}\mid\mathrm{past}]\le (3k/2)/(3k/2+4q)<1$. Minkowski and induction give $\sup_j\|m_j\|_2=O(d)$ for \emph{both} filters, not a pathwise bound. The lower hazard $k/2$ gives expected next gap at most $2/k$, hence $\E\int_0^\tau m(u)^2\,\dd u=O(d^2)$ by $|m(u)|\le|m_j|+d/(2q)$. Conditional next-gap KL is the expected integral up to that gap of $\lambda_0\log(\lambda_0/\lambda_1)-\lambda_0+\lambda_1$. This follows directly by integrating the two bounded hazard density formulas. The integrand is bounded by $(\lambda_0-\lambda_1)^2/\lambda_1\le(4/k)d^2(m_0^2+m_1^2)$. Summing gives at most $CNd^4$. Any successful two-sided test requires KL at least $(1-2\beta)\log[(1-\beta)/\beta]$.

For the upper the exact Palm hit probability by two-by-two inversion is
\[
 p_q=\frac{k}{k+s}+\frac{d^2s^2}{k(k+s)[(k+s)(k+s+2q)-d^2]} .
\]
The separation divided by $d^2$ tends to a strictly positive magnitude; the ordering has one sign for every $s>0$, so mixing cannot cancel it. Uniform positivity of the two possible event kernels for $0\le d\le k/2$ gives a common Poisson-equation concentration bound for the single-step hit frequency. Test at the midpoint of the two known values. This uses dependent observations, without supplying hidden states to the estimator. At $d=0$ no speed is identifiable. Unknown contrasts, arbitrary speed alternatives and arbitrary rate units are not covered.
\end{proof}

\section{Checks and limits}
The algebraic identification statements concern population probabilities. The tests below are calculations in specified models, not detector performance measurements. The single-layer inversion was checked against exact count dynamic programming and direct principal determinants, including sparse equal-hold data, a rank-one iid transition and a prescribed nonstationary start. Small odd and even rings give their first unequal layers and signs by direct enumeration. For ten states and half reset the first-layer total variation is $1/184320$, the selected bag gap $1/737280$ and an ordered pair gap $1/120$. In a six-state example with tied rotation speeds, the first uniform mask at timer rate $2$ leaves a relative sign undetermined. A ramp mask resolves it up to overall reversal: the first calculation used rate $3$ on the ramp; a separate exact replay used rate $2$ on both masks. A uniform second mask failed the design test. Finite switched-histogram laws with a parity-selected second mask need not agree exactly under reversal, in accord with the boundary term in the excursion bound.

An optical control with three hidden sites, two colours, $k=(1,1,3)$, and rows $(1,3)/4,(3,1)/4,(3,1)/4$ has no identification by just the brightnesses or just the colours. Folding the edges and forming the $1024$ five-step guarded cells gives exact recovery of directed rates, brightnesses and optical rows up to relabelling. A separate rank-two realization of a three-site model predicted $64$ off-design three-gap transforms. At one colour and three distinct brightnesses, $32$ five-bit cells suffice in the exact example. These are model calculations, not observed detector efficiencies.

A range-readout stress test illustrates a different failure mode. For the three-state $4,1$ ring at $T=0.15$ with $10^5$ frames \emph{per duration}, 150 simulated replicates gave tenth and ninetieth percentiles of estimated-to-true total entropy of $0.700$ and $1.296$. At $10^6$ they were $0.914$ and $1.102$. At $T=0.80$ and $10^4$ frames per duration, $111$ of $150$ replicates missed a required singleton entirely. Figure~\ref{fig:range} shows all nine settings, including failed replicates. These results concern a clipped plug-in estimator. They should not be read as intrinsic sample lower bounds, or applied to the photon protocols.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/range.pdf}
\caption{Clipped entropy estimates for a three-state ring with rates $4,1$ using the visited-set instrument at durations $T$ and $2T$. Dots show medians; bars span empirical 10th to 90th percentiles among defined replicates, not confidence intervals. The rust row marks the only setting with undefined replicates: at $T=0.80$ and $10^4$ frames per duration the quantiles use just 39 of 150 runs. The measurements are visited sets, not photon timing records; the dashed line at ratio one marks exact agreement with the true total entropy.}\label{fig:range}
\end{figure}

All settings above are theoretical measurements on the stated models. Population equality does not equate finite-sample likelihoods. The known-labelled affinity alternative, the stationary reversal orbit, and the observational equivalence class of a hidden emitter are three distinct targets. Dark states, detector afterpulsing, unknown state-dependent acceptance, non-Markov dwell times, unreported reservoir channels and uncalibrated time units can invalidate the interpretation. In particular, state-path dissipation need not count hidden physical heat. The sharp universal bag length without positive holds, practical margins for small fixed clock panels, and statistical costs close to optical collisions outside the calibrated two-speed family remain open here.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. Gemini Neon High reviewed the illustrated manuscript. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}